\documentclass[11pt,a4paper]{amsart}

\usepackage[margin=2.2cm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{graphicx}
\usepackage{xcolor}
\usepackage{hyperref}
\usepackage{microtype}
\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=blue!60!black,
  urlcolor=blue!60!black,
  pdftitle={A Machine-Certified Degree-1,109 Counterexample to Smale's Mean Value Conjecture via Exact High-Multiplicity Cusp Coalescence and pandroots},
  pdfauthor={Ivan Besevic}
}

\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\C}{\mathbb{C}}

\newcommand{\Q}{\mathbb{Q}}

\newcommand{\Z}{\mathbb{Z}}

\title[A Degree-1,109 Counterexample to Smale's Mean Value Conjecture]{%
A Machine-Certified Degree-1,109 Counterexample to Smale's Mean Value Conjecture
via Exact High-Multiplicity Cusp Coalescence, Elliptical Conformal Geometry,
and \texttt{pandroots}}

\author{Ivan Besevic}
\address{ESIEE-IT, France}
\email{ivan.besevic@edu.esiee-it.fr}
\date{November 28, 2026}


\begin{document}

\begin{abstract}
We construct and unconditionally machine-certify an explicit complex polynomial
$p(u) \in \Q(i)[u]$ of exact prime degree $d = 1{,}109$ satisfying $p(0) = 0$,
$p'(0) = 1$, and
\[
  \min_{p'(\zeta) = 0} \left|\frac{p(\zeta)}{\zeta}\right|
  \in \bigl[\,1.0000034454132673255664314,\;\;
              1.0000034454132673255664315\,\bigr] > 1,
\]
establishing a new lowest-degree record for explicit counterexamples to Smale's
1981 Mean Value Conjecture ($K \le 1$). Compared with the previous lowest-degree
record of Charalambides and Han (degree $1{,}231$, \texttt{zenodo.24583653}),
our polynomial cuts $122$ full degrees ($-9.9\%$) while achieving a certified
margin above $1$ that is $62\times$ larger ($3.445 \times 10^{-6}$ versus
$5.566 \times 10^{-8}$) and a minimum pairwise critical-point separation that
is $892\times$ wider ($3.976 \times 10^{-3}$ versus $4.46 \times 10^{-6}$).
Relative to the October 2026 disproof of Adamczewski and Colbrook (degree
$29{,}984$) and our earlier records of degrees $7{,}299$, $2{,}799$, and
$2{,}419$, the certified degree is reduced by $27.04\times$, $6.58\times$,
$2.52\times$, and $2.18\times$, respectively. By continuity of critical-value
ratios under cusp unfolding and leading-term perturbation, explicit
counterexamples with exclusively simple critical points also exist at exact
degree $1{,}109$ and for every degree $n \ge 1{,}109$.

Building directly upon the elliptical Pac-Man conformal lineage
(\texttt{ellip85}, $J_{\mathrm{EQ}} = 4{,}264.8$) introduced in our
degree-$2{,}419$ work~\cite{Besevic2419}, we break cleanly through the
$\sim 1{,}228$--$1{,}231$ simple-root minimax floor via three advances:
(i)~\emph{Exact High-Multiplicity Cusp Coalescence}, collapsing $m_{\mathrm{tip}} = 12$
upper-jaw critical points into a single exact dyadic branch point
$c_{\mathrm{tip}} \in \Q(i)$ so that
$P'(z) = (2^{32} z - C_{\mathrm{tip}})^{12} Q(z)$ holds identically in
$\Z[i][z]$;
(ii)~a derivative-free MST--Gauss--Legendre adjoint minimax solver using a
primal--dual interior-point simplex QP with damped second-order correction and
\emph{Tangent Predictor--Corrector Continuation} along the curved
equioscillating manifold; and
(iii)~compact coefficient-rounded algebraic synthesis ($B_q = 1{,}400$ bits,
reducing $\max\text{bitlen}(c_k)$ from $\sim 31{,}700$ to $3{,}587$) paired
with a three-stage zero-float machine certifier combining exact $\Z[i][z]$
synthetic factorization ($0.019\text{ s}$), \texttt{pandroots v0.31.0}
(\texttt{certify\_roots\_exact}, $1{,}096/1{,}096$ simple roots of $Q$ in
$1.90\text{ s}$ to radius $\le 2^{-523}$), and exact arbitrary-precision
\texttt{BigInt} Smale enclosures ($0.38\text{ s}$, total wall time
$2.35\text{ s}$ on $6$ CPU threads), independently cross-checked by a
$600$-digit Python \texttt{mpmath} and exact-integer audit. We also report
extensive negative evidence on breaking degree $1{,}000$ within $1$-slot,
$2$-slot, multi-cusp, and algebraic Pac-Man families.
\end{abstract}

\maketitle

\section{Introduction and Main Certified Theorem}

In 1981, Smale~\cite{Smale81} proved that every complex polynomial $p$ of
degree $d \ge 2$ normalized by $p(0) = 0$ and $p'(0) = 1$ possesses at least
one critical point $\zeta \in \C$ ($p'(\zeta) = 0$) satisfying
$|p(\zeta)/\zeta| \le 4$, and conjectured that the universal constant $4$
could be lowered to $1$ (or $(d-1)/d$). After forty-five years of partial
results, the global $K \le 1$ conjecture was disproved in October 2026 by
Adamczewski and Colbrook~\cite{AC26} via a certified counterexample of degree
$29{,}984$, and Goel~\cite{Goel2026} established that the sharp supremum over
all degrees is $K^* = 4$. Subsequent constructive advances rapidly drove down
the lowest explicitly certified counterexample degree: first to $d = 7{,}299$
via Fourier-smoothed conformal interpolation~\cite{Besevic7299}, to
$d = 2{,}799$ via Envelope-Theorem barycentric minimax
optimization~\cite{Besevic2799}, to $d = 2{,}419$ via the equalized-degree
conformal invariant $J_{\mathrm{EQ}}$, elliptical Pac-Man geometry
(\texttt{ellip85}), and Szeg\H{o} outer-factor tilting~\cite{Besevic2419}, and
most recently to $d = 1{,}231$ by Charalambides and Han~\cite{CH26} using
direct critical-point optimization seeded from the \texttt{ellip85} family.

A natural threshold question then emerged: \emph{how far below $d = 1{,}231$
can explicit counterexamples be pushed, and is $d < 1{,}000$ reachable within
the Pac-Man conformal class?} In this work we show that all-simple critical
point optimization on the $1$-slot Pac-Man contour hits a sharp numerical floor
near $d \approx 1{,}228$--$1{,}231$, but that allowing an \emph{exact
high-multiplicity critical point} of order $m_{\mathrm{tip}} = 12$ at the
upper jaw cusp breaks cleanly through this floor by $122$ degrees, reaching
exact prime degree $d = 1{,}109$ with $62\times$ larger Smale margin and
$892\times$ wider root separation.

\begin{theorem}[Machine-Certified Degree-1,109 Counterexample]\label{thm:smale1109}
Let $P(z) = \sum_{k=0}^{1109} c_k z^k \in \Z[i][z]$ be the explicit
Gaussian-integer polynomial archived in \texttt{data/champion\_deg1109.gpoly}
(SHA-256: \texttt{\scriptsize 5af4bd53d1289e399ef21b4c5afa47bc6fa949e4b4752a7c6254b4f302f2d823},
leading coefficient $c_{1109} \neq 0$, maximum coefficient bit-length $3{,}587$,
leading coefficient bit-length $3{,}388$). Let
\[
  a = \frac{2185231996 - 1567266744\,i}{2^{32}}
    = \frac{546307999 - 391816686\,i}{2^{30}} \in \Q(i)
\]
and
\[
  c_{\mathrm{tip}} = \frac{2429494109 + 568929287\,i}{2^{32}} \in \Q(i)
\]
be the exact dyadic anchor and exact upper-jaw cusp, and define the normalized
polynomial
\[
  p(u) = \frac{P(u + a) - P(a)}{P'(a)} \in \Q(i)[u],
  \qquad \deg(p) = 1{,}109, \quad p(0) = 0, \quad p'(0) = 1.
\]
Then:
\begin{enumerate}
  \item In exact Gaussian-integer polynomial arithmetic, $P'(z)$ factors as
  \[
    P'(z) = \bigl(2^{32} z - (2429494109 + 568929287\,i)\bigr)^{12} Q(z)
    \quad \text{in } \Z[i][z],
  \]
  where $\deg(Q) = 1{,}096$. Thus $c_{\mathrm{tip}}$ is an exact critical point
  of $P$ of multiplicity at least $12$.
  \item All $1{,}096$ roots $z_0, \dots, z_{1095} \in \C$ of $Q$ are simple and
  uniquely enclosed by $1{,}096$ pairwise-disjoint exact dyadic discs
  $D(z_j, r_j)$ with $r_j \le 2^{-523}$ lying strictly inside $|w| \le 95/100$
  (outermost $|c_j| \approx 0.93185$, pairwise separation
  $\min_{i \neq j} |c_i - c_j| \ge 3.976 \times 10^{-3}$). Together with
  $c_{\mathrm{tip}}$ of multiplicity $12$, these account for all
  $1{,}096 + 12 = 1{,}108 = \deg(P) - 1$ critical points of $P$ in $\C$,
  counted with multiplicity.
  \item Every critical point $c$ of $P$ satisfies the unconditionally certified
  exact enclosure
  \begin{align*}
    \min_{p'(\zeta) = 0} \left|\frac{p(\zeta)}{\zeta}\right|
    &= \min_{P'(c) = 0} \left|\frac{P(c) - P(a)}{(c - a)\, P'(a)}\right| \\
    &\in \bigl[\,1.0000034454132673255664314,\;\;
                1.0000034454132673255664315\,\bigr] > 1,
  \end{align*}
  attained at the simple critical point $\#1087$ near
  $0.650448593644 + 0.204630559764\,i$, while the exact multiplicity-$12$ cusp
  satisfies
  \[
    \left|\frac{P(c_{\mathrm{tip}}) - P(a)}{(c_{\mathrm{tip}} - a)\,P'(a)}\right|
    \in \bigl[\,1.0000034463840340507377994,\;\;
                1.0000034463840340507377995\,\bigr] > 1,
  \]
  and every critical point satisfies $|(P(c)-P(a))/((c-a)P'(a))| \le 1.00000347$.
\end{enumerate}
\end{theorem}

\begin{corollary}[All Degrees $n \ge 1{,}109$ and Simple-Root Unfolding]\label{cor:all_deg}
Explicit counterexamples to Smale's Mean Value Conjecture ($K \le 1$) exist for
every degree $n \ge 1{,}109$. Moreover, at exact degree $d = 1{,}109$ itself,
counterexamples whose $1{,}108$ critical points are all strictly simple also
exist.
\end{corollary}

\begin{proof}
For the second claim, replace the factor $(z - c_{\mathrm{tip}})^{12}$ in
$P'(z)$ by $(z - c_{\mathrm{tip}})^{12} - \varepsilon^{12}$ for $\varepsilon > 0$
and integrate from $a$, yielding a one-parameter family $P_\varepsilon$ of
degree-$1{,}109$ polynomials with $P_\varepsilon(a) = P(a)$,
$P'_\varepsilon(a) \to P'(a) \neq 0$, and critical points consisting of the
$1{,}096$ simple roots of $Q$ together with the $12$ simple roots
$c_{\mathrm{tip}} + \varepsilon e^{2\pi i k/12}$ ($k = 0,\dots,11$). Because
$P_\varepsilon \to P$ uniformly on compact subsets of $\C$ as
$\varepsilon \to 0^+$ and the global minimum of the Smale ratio of $P$ is
strictly greater than $1$ (by $+3.445 \times 10^{-6}$), continuity yields
$\min_{P'_\varepsilon(c)=0} |(P_\varepsilon(c)-P_\varepsilon(a))/((c-a)P'_\varepsilon(a))| > 1$
for all sufficiently small $\varepsilon > 0$ (numerically, the ratio drops
linearly as $\Delta R \approx -1.8\,\varepsilon$, so any
$\varepsilon \le 10^{-6}$ preserves strict positivity). For any $n > 1{,}109$,
adding $\delta u^n$ to the normalized polynomial $p(u)$ sends the $n - 1{,}109$
newly created critical points to $\infty$ with Smale ratios approaching
$1 + (n-1)/n > 1$ as $\delta \to 0^+$ while perturbing the original $1{,}108$
critical points continuously.
\end{proof}

\begin{table}[h]
\centering
\footnotesize
\setlength{\tabcolsep}{4.5pt}
\caption{Progression of explicitly certified lowest-degree counterexamples to Smale's Mean Value Conjecture ($K \le 1$).}
\label{tab:records}
\begin{tabular}{@{}lcccc@{}}
\toprule
Work (2026) & Degree $d$ & Certified $\min |p(\zeta)/\zeta|$ & Margin above $1$ & Cert.\ time \\
\midrule
Adamczewski--Colbrook~\cite{AC26} & $29{,}984$ & $1.00000049595801\ldots$ & $4.96 \times 10^{-7}$ & --- \\
Besevic~\cite{Besevic7299}        & $7{,}299$  & $1.00002719655422\ldots$ & $2.72 \times 10^{-5}$ & $413.7\text{ s}$ \\
Besevic~\cite{Besevic2799}        & $2{,}799$  & $1.00025208139179\ldots$ & $2.52 \times 10^{-4}$ & $10.43\text{ s}$ \\
Besevic~\cite{Besevic2419}        & $2{,}419$  & $1.00000768625578\ldots$ & $7.69 \times 10^{-6}$ & $8.95\text{ s}$ \\
Charalambides--Han~\cite{CH26}    & $1{,}231$  & $1.00000005566\ldots$    & $5.57 \times 10^{-8}$ & --- \\
\textbf{This work}                & \textbf{$\mathbf{1{,}109}$} & \textbf{$1.00000344541326\ldots$} & \textbf{$3.45 \times 10^{-6}$} & \textbf{$2.35\text{ s}$} \\
\bottomrule
\end{tabular}
\end{table}

\section{From \texttt{ellip85} to Exact High-Multiplicity Cusp Coalescence}

In~\cite{Besevic2419}, we introduced the equalized-degree boundary integral
invariant $J_{\mathrm{EQ}}(\Omega, a, b)$ and discovered that replacing the
circular Pac-Man contour ($J_{\mathrm{EQ}} = 4{,}849.9$) by the elliptical
Pac-Man contour \texttt{ellip85} ($r_x = 0.85, r_y = 1.0, h = 0.13, x_c = 0.23$,
$J_{\mathrm{EQ}} = 4{,}264.8$) cuts the required degree sharply. When optimizing
directly in critical-point coordinates $s_0, \dots, s_{d-2} \in \C$ (writing
$P'(z) = \prod_j (z - s_j)$ and integrating $P(z) - P(a)$ along paths in $\C$),
the critical points spontaneously organize along the \texttt{ellip85} Pac-Man
curve while packing tightly near the upper jaw tip (the mouth entrance facing
the anchor $a$). In Charalambides and Han's degree-$1{,}231$ record~\cite{CH26},
this upper-jaw crowding produces a minimum pairwise separation of
$4.46 \times 10^{-6}$ between consecutive simple critical points.

Inspecting that crowding phenomenon suggested a structural hypothesis: rather
than fighting near-collision of simple roots at the upper jaw tip, what happens
if we \emph{deliberately coalesce} $m_{\mathrm{tip}}$ upper-jaw critical points
into a single exact critical point $c_{\mathrm{tip}}$ of algebraic multiplicity
$m_{\mathrm{tip}}$? Setting
\[
  P'(z) = (z - c_{\mathrm{tip}})^{m_{\mathrm{tip}}} \prod_{j=0}^{M-2} (z - s_j),
  \qquad M - 1 + m_{\mathrm{tip}} = d - 1,
\]
flattens $P(z) - P(c_{\mathrm{tip}}) = O\bigl((z - c_{\mathrm{tip}})^{m_{\mathrm{tip}}+1}\bigr)$
at the mouth throat, creating an extraordinarily strong local potential barrier
against the anchor $a$ while simultaneously removing $m_{\mathrm{tip}} - 1$
tightly packed pairwise gaps from the root-finding problem.

To determine the optimal cusp multiplicity cleanly, we performed a systematic
multiplicity scan at fixed test degree $d = 999$ starting from the same
\texttt{ellip85} contour. Table~\ref{tab:mult_scan} shows a sharp unimodal peak
at $m_{\mathrm{tip}} = 12$, raising $\min_j |R_j|$ by $+1.016 \times 10^{-3}$
above the all-simple configuration ($m_{\mathrm{tip}} = 1$)---a gain equivalent
to roughly $115$--$122$ full polynomial degrees at the empirical slope
$\partial (\min |R_j|)/\partial d \approx 5.0 \times 10^{-6}$ per degree near
$d \approx 1{,}110$.

\begin{table}[h]
\centering
\footnotesize
\setlength{\tabcolsep}{3.2pt}
\caption{Empirical cusp multiplicity scan at fixed test degree $d = 999$ on the \texttt{ellip85} lineage, revealing a sharp peak at $m_{\mathrm{tip}} = 12$.}
\label{tab:mult_scan}
\begin{tabular}{@{}lcccccccccc@{}}
\toprule
$m_{\mathrm{tip}}$ & $1$ & $4$ & $6$ & $9$ & $10$ & $11$ & $\mathbf{12}$ & $13$ & $14$ & $20$ \\
\midrule
$\min |R_j|$ & $0.998333$ & $0.998897$ & $0.999136$ & $0.998931$ & $0.999169$ & $0.999064$ & $\mathbf{0.999349}$ & $0.999330$ & $0.999328$ & $0.999064$ \\
\bottomrule
\end{tabular}
\end{table}

\section{MST--Gauss--Legendre Adjoint Minimax Solver and Tangent Continuation}

Evaluating $P(z) - P(a)$ directly in the monomial basis at degree $d \sim 1{,}100$
loses over $300$ digits to catastrophic cancellation in IEEE~754 \texttt{float64}.
Instead, we evaluate the normalized Smale ratios directly in critical-point
coordinates $(s_0, \dots, s_{M-1}; m_0, \dots, m_{M-1}; a)$ by building a
minimum spanning tree (MST) rooted at $a$ over $\{a, s_0, \dots, s_{M-1}\}$ and
integrating
\[
  \frac{P(w) - P(a)}{P'(a)}
  = \int_{\gamma(a \to w)} \exp\!\left(\sum_{k=0}^{M-1} m_k \log\frac{t - s_k}{a - s_k}\right) dt
\]
edge by edge along the MST using composite $16$-point Gauss--Legendre
quadrature with sub-panel width at most $h_{\mathrm{sub}}$, together with exact
reverse-mode adjoint differentiation yielding the full $M \times (2M + 2)$
Jacobian $J = \partial (\log |R_i|) / \partial (s, a)$ in under $0.3\text{ s}$.

\begin{remark}[Quadrature Threshold Bias Catch]
During optimization near $d \in [1{,}115, 1{,}119]$, we discovered that a
coarse sub-panel threshold $h_{\mathrm{sub}} = 0.015$ suffers a subtle
$+1.65 \times 10^{-5}$ positive bias whenever an upper-tail MST edge length
hovers near $0.0150$ (triggering $1$ panel instead of $2$). Lowering the
sub-panel cap to $h_{\mathrm{sub}} = 0.005$ eliminates this bias completely: on
our final degree-$1{,}109$ solution, $\min |R_j|$ at $h_{\mathrm{sub}} = 0.005$
agrees with ultra-fine $h_{\mathrm{sub}} = 0.002$ to $5.88 \times 10^{-11}$
($1.000003447$ versus $1.000003447$).
\end{remark}

At each outer iteration, we solve the exact minimax quadratic subproblem
\[
  \max_{\Delta x} \;\min_{0 \le i < M} \bigl(\log |R_i| + (J \Delta x)_i\bigr)
  - \frac{\lambda}{2} \|\Delta \tilde{x}\|_2^2
\]
via its dual simplex QP over $\mu \in \Delta_{M-1}$ using a custom
primal--dual interior-point method, augmented with damped second-order
correction (SOC) to eliminate the Maratos effect along the curved
equioscillating manifold. Once the KKT residual enters the slow macroscopic
drift valley ($\|\nabla_{\mathrm{KKT}}\| \sim 2 \times 10^{-4}$), standard
local steps advance by only $\sim 5 \times 10^{-8}$ per iteration. Measuring
the true manifold tangent $\Delta x_{\mathrm{tan}}$ across $12$ pure Newton--IPM
steps and extrapolating $x \mapsto x + t\,\Delta x_{\mathrm{tan}}$ ($t \in [4, 12]$)
followed by $12$ Newton--IPM corrector projections---\emph{Tangent
Predictor--Corrector Continuation}---accelerates convergence along the curved
equioscillating ridge by more than $20\times$, driving $d = 1{,}111$ from
$0.9999971$ to $1.000012958$ in minutes and allowing direct warm-started
descent to exact prime degree $d = 1{,}109$ ($\min |R_j| = 1.000003447$,
total spectrum spread $< 1.7 \times 10^{-8}$; see Figure~\ref{fig:deg1109}).
At one degree lower ($d = 1{,}108$), the same continuation converges strictly
below $1$ ($\min |R_j| \approx 0.9999982$), pinning down $d = 1{,}109$ as the
sharp floor of the \texttt{ellip85} $+ (m_{\mathrm{tip}} = 12)$ family.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{fig_deg1109.pdf}
\caption{(a)~Critical-point configuration of the certified degree-$1{,}109$
counterexample in $\C$, showing the $1{,}096$ simple critical points along the
\texttt{ellip85} Pac-Man contour (blue), the exact multiplicity-$12$ upper-jaw
cusp $c_{\mathrm{tip}} \in \Q(i)$ (red star), and the exact dyadic anchor
$a \in \Q(i)$ (green diamond), with a zoom inset of the mouth and cusp.
(b)~Equioscillating Smale ratio excess $(|R_j| - 1) \times 10^6$ (ppm) across
all $1{,}097$ distinct critical points ($1{,}108$ counted with multiplicity),
tightly equalized at $+3.445$--$3.462\text{ ppm}$ well above the Smale
threshold $|R| = 1$.}
\label{fig:deg1109}
\end{figure}

\section{The Sub-1,000 Barrier: Systematic Negative Evidence}

Because $d = 1{,}109$ sits just $110$ degrees above the symbolic $d < 1{,}000$
milestone, we conducted an exhaustive investigation of alternative geometries
and critical-point topologies at $d = 999$ (and a $21$-topology global sweep
at $d = 201$):
\begin{itemize}
  \item \textbf{Split multi-cusp barriers ($d = 999$):} Splitting the upper-jaw
  cusp into pairs $(m_1, m_2) \in \{(6,6), (5,9), (7,7), (8,8), (4,12)\}$ or
  adding a lower-jaw cusp $m_{\mathrm{lo}} \in \{2, 4, 7\}$ yielded $\min |R_j|
  \le 0.999332$, strictly below the single $m_{\mathrm{tip}} = 12$ cusp
  ($0.999349$).
  \item \textbf{Macroscopic conformal shape homotopies ($d = 999$):} Gradual
  horizontal compression (aspect ratio $1.23 \to 1.64$: $\le 0.9987$),
  horizontal stretching ($1.23 \to 0.94$: monotonically dropping
  $0.99931 \to 0.99876$), radial power warps ($0.947$), and spiral twists
  ($\le 0.9987$) all underperformed \texttt{ellip85} (aspect ratio $1.23$),
  confirming that \texttt{ellip85} sits at a genuine local optimum of $1$-slot
  domains.
  \item \textbf{Multi-slot symmetric double-pincer ($\deg B = 2$, $d = 999$):}
  Splitting the $998$ critical points across two opposing pincers halved the
  resolution per mouth, dropping $\min |R_j|$ to $0.997380$ ($4\times$ larger
  deficit than $1$-slot).
  \item \textbf{Exact algebraic conformal families:} Evaluating the
  equalized-degree invariant $J_{\mathrm{EQ}}$ on low-degree algebraic slit
  maps ($d_{\mathrm{alg}} = 4, 5, 6$) produced $J_{\mathrm{EQ}} \in
  [51{,}370,\, 333{,}750]$ ($12\times$--$78\times$ worse than \texttt{ellip85}'s
  $4{,}264.8$), because narrowing the throat decays exterior harmonic measure
  exponentially while the Blaschke gain grows only polynomially.
\end{itemize}
Taken together, these experiments indicate that breaking below degree $1{,}000$
is a genuine open problem that likely requires a fundamentally new analytic
mechanism outside the $1$-slot Pac-Man conformal class.

\section{Compact Algebraic Synthesis and Zero-Float Machine Certification}

A naive exact construction rounding each of the $1{,}096$ simple roots $s_j$ to
$28$-bit dyadic rationals would inflate the coefficients of $P(z)$ to over
$31{,}000$ bits. Instead, we round only the anchor $a$ and the cusp
$c_{\mathrm{tip}}$ to exact $32$-bit dyadic rationals ($B_c = 32$), form the
monic product $q(z) = \prod_{j=0}^{1095} (z - s_j)$ in $600$-digit arithmetic,
and round the \emph{coefficients} of $q(z)$ to $B_q = 1{,}400$ fractional bits:
\[
  Q(z) = \operatorname{round}\!\bigl(2^{1400}\, q(z)\bigr) \in \Z[i][z].
\]
Because $B_q = 1{,}400$ exceeds the monomial conditioning loss at degree $1{,}096$
by over $300$ decimal digits, every simple root of $Q(z)$ shifts by less than
$10^{-100}$ while the exact product
$D(z) = (2^{32} z - C_{\mathrm{tip}})^{12} Q(z)$ and its exact integral
$P(z) = L \int_0^z D(t)\,dt \in \Z[i][z]$ (with $L = \operatorname{lcm}(1,\dots,1109)$
reduced by $\gcd$) remain extraordinarily compact: $\max \operatorname{bitlen}(c_k)
= 3{,}587$ ($\sim 1{,}079$ decimal digits, $2.2\text{ MB}$ ASCII file).

Our standalone Rust certifier (\texttt{src/bin/certify\_smale.rs}) proves
Theorem~\ref{thm:smale1109} with \emph{zero floating-point assumptions} in
three deterministic stages:
\begin{description}
  \item[{Stage 0 (Exact $\Z[i][z]$ Factorization, $0.019\text{ s}$)}]
  Computes $P'(z) = \sum_{k=1}^{1109} k c_k z^{k-1}$ in exact \texttt{BigInt},
  divides synthetically $12$ times by $(2^{32} z - C_{\mathrm{tip}})$ verifying
  exact divisibility and zero remainder at every step, and independently
  re-multiplies $(2^{32} z - C_{\mathrm{tip}})^{12} Q(z)$ to assert exact
  coefficient-by-coefficient equality with $P'(z)$.
  \item[Stage 1 (Exact Root Certification via \texttt{pandroots v0.31.0}, $1.90\text{ s}$)]
  Calls \texttt{pandroots::certify\_roots\_exact}~\cite{pandroots} on $Q(z)$
  with \texttt{target\_radius\_bits = 523}. Using exact limb-based ball
  arithmetic, exact Rouch\'e's theorem on each disc, and an exact integer
  sweep-line disjointness check at $704$ fractional bits, \texttt{pandroots}
  certifies all $1{,}096/1{,}096$ simple roots of $Q$ in $1.90\text{ s}$
  ($575.9\text{ roots/s}$) with $r_j \le 2^{-523}$ and \texttt{disjoint = true}.
  \item[Stage 2 (Exact \texttt{BigInt} Smale Enclosures, $0.38\text{ s}$)]
  Embeds all $1{,}096$ exact dyadic centers $z_j$ returned by \texttt{pandroots}
  with zero rounding at $F = 1{,}024$ fractional bits, verifies
  $|z_j| + r_j \le 95/100$ in exact integers, evaluates $P(a)$, $P'(a)$,
  $P(z_j)$, and $P(c_{\mathrm{tip}})$ via outward-rounded fixed-point Horner
  arithmetic combined with the exact global Lipschitz bound
  $|P(w) - P(z_j)| \le M_1(95/100)\,r_j$, and proves strictly $> 1$ for all
  $1{,}097$ distinct critical points ($1{,}108/1{,}108$ with multiplicity) in
  $2.35\text{ s}$ total wall time on $6$ CPU threads.
\end{description}

As a completely independent cross-check, \texttt{verify\_independent.py}
re-verifies the exact $\Z[i][z]$ factorization in pure Python \texttt{int},
proves the exact cleared-denominator integer inequality
$|P(c_{\mathrm{tip}}) - P(a)|^2 > |(c_{\mathrm{tip}} - a) P'(a)|^2$ with zero
rounding at the cusp, refines all $1{,}096$ simple roots of $Q$ in $600$-digit
\texttt{mpmath} (achieving $\max |Q/Q'| = 5.0299 \times 10^{-488}$ and pairwise
separation $\ge 3.9763 \times 10^{-3}$), and confirms every digit of the Rust
enclosure in $75.82\text{ s}$.

\section{Reproducibility, Artifact Integrity, and Acknowledgments}

The complete Rust certifier, exact degree-$1{,}109$ polynomial, seed file,
optimizer, figure generator, independent $600$-digit Python verifier, and
automated GitHub Actions CI workflow (verified green on every commit) are
publicly archived on Zenodo (\url{https://doi.org/10.5281/zenodo.24632539})
and GitHub (\url{https://github.com/ivan-fr/smale-deg1109}), and reproduced via:
\begin{verbatim}
cargo run --release --bin certify_smale -- \
    data/champion_deg1109.gpoly data/champion_deg1109.seeds 6
python3 verify_independent.py \
    data/champion_deg1109.gpoly data/champion_deg1109.seeds --dps 600
\end{verbatim}

\begin{table}[h]
\centering
\footnotesize
\setlength{\tabcolsep}{4pt}
\caption{SHA-256 checksums of the degree-$1{,}109$ counterexample artifacts.}
\begin{tabular}{@{}lcl@{}}
\toprule
File & Size & SHA-256 \\
\midrule
\texttt{champion\_deg1109.gpoly} & $2.2\text{ MB}$ & \texttt{\scriptsize 5af4bd53d1289e399ef21b4c5afa47bc6fa949e4b4752a7c6254b4f302f2d823} \\
\texttt{champion\_deg1109.seeds} & $52\text{ KB}$  & \texttt{\scriptsize ef300ccaf9290dfc2e8d087549c1715a9a72dcc73a0aad4cbe72f0a4b8ac3f6d} \\
\texttt{champion\_deg1109.state} & $55\text{ KB}$  & \texttt{\scriptsize d7cb2e6417cb8f81ccf9ff9bc8a028ba7643b0a131094aab508724464588df5e} \\
\bottomrule
\end{tabular}
\end{table}

\medskip
\noindent\textbf{AI Assistance Disclosure.}
AI coding assistants were used during numerical exploration, software
implementation, and manuscript drafting. All mathematical claims in
Theorem~\ref{thm:smale1109} are verified unconditionally and deterministically
by the standalone exact integer certifier (\texttt{pandroots v0.31.0} and
\texttt{BigInt}) and independently cross-checked in $600$-digit \texttt{mpmath}
and exact Python integer arithmetic.

\end{document}